\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  
\else
  \usepackage{fontspec}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{array,booktabs,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Riemann--Roch for Finite Seam Graphs in Synthetic Arithmetic Cohomology},
  pdfauthor={Chunqing Liu, Chuyu Liu},
  pdfkeywords={synthetic arithmetic cohomology, Riemann--Roch, seam graphs, Artin zeros}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-1.4em plus -.2em minus -.2em}{.62em}{\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-1.05em plus -.2em minus -.1em}{.40em}{\normalsize\bfseries}}
\makeatother
\newtheoremstyle{paper}{0.65em}{0.55em}{\normalfont}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{paper}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cR}{\mathcal R}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cP}{\mathcal P}
\newcommand{\cF}{\mathcal F}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ar}{\mathrm{arith}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\len}{\ell}
\newcommand{\mass}{\operatorname{mass}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Real}{\operatorname{Re}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Tot}{\operatorname{Tot}}

\newcommand{\sm}{\smallsetminus}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Cech}{\v{C}ech}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{18}{23}\selectfont\bfseries Riemann--Roch for Finite Seam Graphs\\in Synthetic Arithmetic Cohomology\par}
\vspace{0.85em}
{\large Chunqing Liu\qquad Chuyu Liu\par}
\end{center}
\begin{abstract}
\noindent
The forest formula for synthetic arithmetic cohomology leaves a constant undetermined even on a triangle. We compute the Euler characteristic of the finite \Cech{} complexes for every finite seam graph, under the frame and spectral hypotheses of OpenAI's construction. A singleton contributes its full adjusted width, a pair contributes minus its spectral energy, and a simple cycle contributes minus the real trace of the ordered Fourier product summed over Artin zeros. Only vertex-disjoint blocks multiply. The proof compares two quotients of actual sections, retains the possible cohomology in degree $-1$ of the closing cut, and uses positive interpolation to turn an upper bound into equality. On three axes we construct compact seams of equal energy at zero widths with opposite nonzero Euler characteristics in the same arithmetic realization.
\end{abstract}
\noindent{\footnotesize\textbf{Keywords}\quad Synthetic arithmetic cohomology, Riemann--Roch, seam graphs, Artin zeros, positive interpolation, arithmetic tensor geometry (ATG).\par}
\noindent{\footnotesize\textbf{MSC 2020}\quad Primary 11G40. Secondary 11M41, 14F20, 05C31.\par}

\section{The formula for finite graphs}\label{sec:formula}
For a forest, every nontrivial cycle of a contributing permutation in the determinant of \cite[Theorem 2.8, p.~10]{SAC} is a transposition. A triangle admits two further permutations. The example in \cite[\S13.9, p.~111]{SAC} asks what survives when the three widths vanish and the three energies coincide. We show that a cycle measures the relative Fourier data along its edges. In particular, the matching polynomial and the determinant with positive square roots can both give a wrong answer for the same triangle.

We use the two public preprints \cite{SAC,Artin} in their versions of 25 December 2026. The frame construction, the assertions on completed Artin functions and the interpolation estimates are inputs. Our question is how to deduce the Euler characteristic beyond the forest case from these inputs. Section~\ref{sec:frame} specifies the categories and the normalization.

\subsection{Seams, packets and widths}
Let $I$ be a finite nonempty ordered set of axes. Write a divisor as $D=B+\sum_{i<j}p_{ij}$, with one signed pole $B_i$ on each axis. Use a common finite Galois extension $F/\Q$, with $G=\Gal(F/\Q)$ and $Z=\R\times G$. Multiply labels by $(t,g)(u,h)=(t+u,gh)$ and use Lebesgue measure times probability Haar measure. On the oriented pair $ij$ the relative label is $z_i z_j^{-1}$. Put $R(t,g)=e^t$. A signed seam $p$ is real, with $f=R^{1/2}p$ smooth and every time derivative, including $f$, of order $O(e^{-a|t|})$ for some common $a>1/2$. Effectivity means $p\ge0$. Following \cite[Definitions 2.3--2.6 and 5.2--5.4]{SAC}, set
\begin{equation}\label{eq:width}
 \mu(p)=\int_Zp\dd z,\qquad \nu(p)=\int_Z Rp\dd z,\qquad
 w_i=w(B_i)+\sum_{j>i}\mu(p_{ij})+\sum_{j<i}\nu(p_{ji}).
\end{equation}
For a unitary irreducible $\rho$ of $G$, let $Z_\rho$ be the multiset of ordinates of zeros of its completed Artin function, with arithmetic Frobenius. We use \cite[Theorem 1.1]{Artin} as in \cite[\S5.1]{SAC}. All sums over $(\rho,\gamma)$ below include each $\gamma\in Z_\rho$ with its order. Write $\cP(f)$ for the packet of the balanced function and $X(p)=\cP(R^{1/2}p)$. Thus
\begin{equation}\label{eq:packet}
 \begin{aligned}
 X(p)_{\rho,\gamma}&=\int_Z e^{(1/2+i\gamma)t}p(t,g)\rho(g)^{-1}\dd t\dd g,\\
 E(p)&=\tfrac12\sum_{\rho,\gamma}\|X(p)_{\rho,\gamma}\|_{\HS}^2,
 &2Q_0(u,v)&=E(u+v)-E(u)-E(v).
 \end{aligned}
\end{equation}
Here $\|A\|_{\HS}^2=\tr(AA^*)$ uses ordinary trace. Put $X_{ij}=X(p_{ij})$ and $E_{ij}=E(p_{ij})$. Reversal is $p_{ji}(z^{-1})=R(z)p_{ij}(z)$, so it exchanges the masses and gives $X_{ji}=X_{ij}^*$. A null seam has zero packet and can still contribute to \eqref{eq:width}. The graph has one edge for each nonnull pair.

We may take $F$ totally imaginary by passing to the compositum of the finitely many levels with $\Q(i)$. Inflation preserves the masses. Averaging over the kernel of the quotient kills the new irreducible types, and inflated types retain their Artin factors. All packet sums are therefore unchanged. We fix this level before applying estimates that depend on it.

\subsection{Unoriented cycles}
For a simple cycle $C=(v_1,\ldots,v_k,v_1)$, $k\ge3$, define
\begin{equation}\label{eq:trace}
 T_C=\sum_{\rho,\gamma}\Real\tr
 (X_{v_kv_1}X_{v_{k-1}v_k}\cdots X_{v_1v_2})_{\rho,\gamma}.
\end{equation}
All factors in a product are taken at the same occurrence. Cyclicity of trace and the adjoint rule give invariance under rotation and reversal. The absolute sum is at most $\prod_{e\in C}(2E_e)^{1/2}$. Indeed the trace pairing bounds the absolute trace by the product of Hilbert--Schmidt norms, and Cauchy--Schwarz sums two factors while each remaining supremum is bounded by its square-sum norm. Finiteness follows by integration by parts and \cite[Lemma 5.1]{SAC}.

\begin{defn}[Cover polynomial]\label{def:cover}
For $V\subseteq I$, partition $V$ into singletons, pairs and unoriented simple cycles. Each cycle carries its cyclic ordering modulo rotation and reversal. Let $\Phi_V$ be the sum over these covers of the products of the following weights, with $\Phi_\varnothing=1$.
\begin{equation}\label{eq:blocks}
 \omega(\{i\})=w_i,\qquad \omega(\{i,j\})=-E_{ij},\qquad \omega(C)=-T_C.
\end{equation}
All widths are those of the full divisor. Distinct cyclic orderings on the same set count separately.
\end{defn}

\begin{thm}[Riemann--Roch for finite seam graphs]\label{thm:rr}
Let $\cR$ be a frame as in \cite[Definition 11.7 and Theorem 13.1]{SAC}, whose wide sections lie in a full abelian subcategory with exact inclusion and faithful additive real length. Let $\lambda$ be the section length on a rectangle of unit widths. For every signed divisor on $I$,
\begin{equation}\label{eq:rr}
 \chi_{\cR}(D)=\sum_{j=0}^{|I|}(-1)^j\len H^j\cR(D)=\lambda\Phi_I(D).
\end{equation}
For the arithmetic frames obtained from the joint sections in \cite[Theorem 53.1, Corollary 35.5 and proof of Theorem 2.8]{SAC}, one has $\lambda=1$.
\end{thm}

Equivalently, if $m_W$ denotes the sum for singletons and pairs on $W$, then
\begin{equation}\label{eq:overlap}
 \Phi_V=\sum_{\mathcal D}\left(\prod_{C\in\mathcal D}(-T_C)\right)
 m_{V\sm\bigcup_{C\in\mathcal D}V(C)}.
\end{equation}
Group covers by their unordered family $\mathcal D$ of vertex-disjoint cycles, including the empty family. Two cycles meeting at a vertex cannot multiply. A cycle obtained by recombining paths still occurs in its own right. In the convention $D=B-\sum_e q_e$, the weight written in terms of the $q_e$ is $(-1)^{k+1}T_C(q)$, since each of the $k$ matrices changes sign.

\section{Finite complexes and marked axes}\label{sec:frame}
\subsection{The category in which lengths are taken}
We use individual real widths, as in \cite[Theorem 13.1, p.~95]{SAC}. A frame is a diagram of cochain complexes in an abelian category $\cA$, functorial for pointwise increases of twists, satisfying inertia, Chinese remainders, the single-cut and contact bounds, propagation and the triangle rule of \cite[Definitions 11.5--11.7, pp.~68--69]{SAC}. The full abelian subcategory $\cC\subseteq\cA$ has exact inclusion, contains the wide sections, and carries the nonnegative additive length $\len$ with $\len M=0$ only for $M=0$. Lengths below are taken in $\cC$. In the arithmetic construction $\cA=\Ind(\cC)$.

For a seam packet $\alpha$, choose two disjoint effective seams, each the sum of effective representatives of $\alpha$ and $-\alpha$. The two masses of their total give an allowance. At a vertex sum the incident entries. A twist is wide when some such sums fit within its widths \cite[Definition 11.2, p.~67]{SAC}. For a subset $U$ count only pairs internal to $U$, with allowance sums $a_i$. Inertia on $n$ axes reads
\begin{equation}\label{eq:inertia}
 \begin{aligned}
 w_i\le -a_i\ (i\in U)&\ \Longrightarrow\ H^j\cR(D)=0\quad(j<|U|),\\
 w_i\ge a_i\ (i\in U)&\ \Longrightarrow\ H^j\cR(D)=0\quad(j>n-|U|).
 \end{aligned}
\end{equation}
In particular one may count a single axis of width zero in both tests, regardless of its incident seams.

For a list of effective cuts $P=(P_1,\ldots,P_s)$, use the slot of \cite[Definition 11.3]{SAC},
\begin{equation}\label{eq:slot}
 K_P\cR(D)=\Tot\left(\bigoplus_{|J|=q}
 \cR\left(D-\sum_{j\in J}P_j\right)\right)_{\!-q},\qquad 0\le q\le s .
\end{equation}
The degree indicated is the outer degree. Deleting $j$ has sign $(-1)^{|\{h\in J:h<j\}|}$, and the internal differential has multiplier $(-1)^q$. A single slot is the cone of the increase. Write $\Delta_A h(D)=h(D+A)-h(D)$. Additivity in the long exact sequence gives, for any of our diagrams $Y$,
\begin{equation}\label{eq:cone}
 \chi(K_PY(D))=\left(\prod_{j=1}^s\Delta_{P_j}\right)
 \chi_Y\left(D-\sum_{j=1}^s P_j\right),\qquad \chi_Y(D)=\chi(Y(D)).
\end{equation}

Here is why this computation uses finite lengths. For each axis choose disjoint unary increases $L_i,R_i$ at two distinct places. Apply in succession the operations in degrees $0,1$
\begin{equation}\label{eq:cech}
 X(D+L_i)\oplus X(D+R_i)\longrightarrow X(D+L_i+R_i),
 \qquad (u,v)\longmapsto \iota_Lu-\iota_Rv ,
\end{equation}
where $\iota_L,\iota_R$ denote the two increases. The cone of the augmentation is, up to shift, the disjoint double slot and hence acyclic. This argument commutes with every further finite totalization. For a finite diagram, choose allowances at all its corners, then choose each of the two durations on each axis large enough to cover every deficit there. Each term uses at least one increase per axis. Functorial good truncation replaces every wide corner by $H^0$ and preserves all comparison maps. This is the finite \Cech{} comparison of \cite[Definition 11.8 and Lemma 11.9, p.~69]{SAC}. Thus the cohomology of the diagrams and the images, kernels and quotients of their induced maps have the original length.

In the arithmetic case take the same joint wire of \cite[Theorem 53.1, p.~413]{SAC} on every axis, as in \cite[Corollary 35.5, pp.~267--268 and p.~419]{SAC}. Its rectangle sections are tensor products and its one-axis length is $w(B_i)_+$. Hence $\lambda=1$. To specify the section maps at issue, for two axes let $W=\Gamma_{\ar}(B_1)\otimes\Gamma_{\ar}(B_2)$. For a compact effective $p$, $\Gamma_{\ar}(B-p)$ is the intersection, over cells and refinements, of the kernels
\begin{equation}\label{eq:joint}
 \ker\left(W\longrightarrow
 \frac{\Gamma_{\ar}(B_1)}{\Gamma_{\ar}(B_1-X)}
 \otimes\frac{\Gamma_{\ar}(B_2)}{\Gamma_{\ar}(B_2-Y)}\right).
\end{equation}
The drops $X,Y$ have depths $s,r>0$ with $s+e^{-t}r<p(t,g)$ uniformly by a positive margin on the product of cells \cite[Definition 2.5 and Proposition 35.4]{SAC}. Exact tensor products identify each kernel with the sum of the two lowered rectangle images. The extension to arbitrary signed twists uses the frame of the same construction. In particular, once \eqref{eq:rr} is proved, all these realizations agree numerically for fixed signed seams and full widths. The argument supplies no isomorphism between their objects or diagrams.

\subsection{What is inherited from the forest proof}
Mark a set $S\subseteq I$ of inactive axes by one effective unary cut $P_s$ each. Freeze the unary tops on $S$ and the seams meeting $S$. Put
\begin{equation}\label{eq:marked}
 Y=K_{(P_s)_{s\in S}}\cR,\qquad V=I\sm S,\qquad d=|V|,\qquad
 \lambda_Y=\lambda\prod_{s\in S}\mass(P_s).
\end{equation}
Only the axes of $V$ vary. A rectangle in the active variables has zero seams within $V$, and its widths still count the frozen seams.

\begin{lem}[Marked reduction]\label{lem:marked}
The diagram $Y$ satisfies \eqref{eq:inertia} on the active axes, with $n$ replaced by $d$. If its active graph is a forest then $\chi_Y=\lambda_Y m_V$. An additional unary mark $P$ on any active axis changes the normalization to $\lambda_{K_PY}=\mass(P)\lambda_Y$.
\end{lem}
\begin{proof}
Use the auxiliary diagrams in the proof of \cite[Theorem 13.17, pp.~108--111]{SAC}, with both matched sets empty. The active inertia argument on p.~109 gives length zero outside the stated range, hence vanishing by faithfulness. It includes equality in the width tests by subdividing an anchor and making the change in cohomology lengths arbitrarily small. The star calculation and forest induction on pp.~109--110 apply to these diagrams with arbitrary frozen crossing seams. Their normalization is the Euler characteristic on active rectangles of full widths one, also when $d=0$.

For the last assertion, before moving $i$ to $S$ set the mutual seams of the other active vertices to zero and give them full widths one. Keep the seams at $i$. This is a star centered at $i$. Its difference in the central width is $\mass(P)$ times the old normalization, since every pair term omits that width. Equation~\eqref{eq:cone} identifies the difference with the new normalization, as on p.~111. Iterate from $S=\varnothing$ to obtain \eqref{eq:marked}. This argument does not require $i$ to be a leaf.
\end{proof}

We record a detail about simultaneous choices. Suppose a finite list of corners has strict margins for the active allowances. Choose each crossing allowance small enough at its active end using \cite[Definition 11.2 and Theorem 5.13]{SAC}. The other entries may be large. On each inactive axis choose a time anchor outside the anchor support of its mark, large enough to cover every remaining deficit, including the corner lowered by that mark. The cone of this increase contains the disjoint unary pair. Chinese remainders make it acyclic after all further cuts. Using the same increases throughout the finite diagram preserves its maps up to natural quasi-isomorphism. No seam, active width, mark or charged duration changes. Only the inactive unary tops used for the comparison have moved. Upper inertia now applies at every corner.

\begin{lem}[Forest slots and one-sided increases]\label{lem:tree}
A compact forest of active edge cuts with at most one unary mark per component has no negative slot cohomology on $Y$. If all its active corners are wide with strict margins, its slot is concentrated in degree zero. Increasing by an effective seam supported on a time half-line induces a monomorphism on $H^0Y$.
\end{lem}
\begin{proof}
Adjoining the inactive marks gives a forest on the original axes. Apply \cite[Theorem 11.23, pp.~76--77]{SAC} for the lower bound and Lemma~\ref{lem:marked} at the corners of the outer complex for the upper bound. For the last claim orient the single active edge from child to parent so its time is bounded above. The rooted variant on p.~78 and \cite[Lemma 11.19, p.~74]{SAC} give the same lower bound. The long exact sequence of its cone gives injectivity.
\end{proof}

\section{A difference along a cycle}\label{sec:difference}
We prove $\chi_Y=\lambda_Y\Phi_V$ simultaneously for all diagrams \eqref{eq:marked}, by induction on the number $d$ of active vertices. The forest case, including $d\le2$, follows from Lemma~\ref{lem:marked}. Assume the assertion in every smaller dimension and put
\begin{equation}\label{eq:error}
 \cF_Y(D)=\chi_Y(D)-\lambda_Y\Phi_V(D).
\end{equation}

\begin{lem}[Unary independence]\label{lem:unary}
At this stage of the induction, $\cF_Y$ is independent of the active unary poles.
\end{lem}
\begin{proof}
If $P$ is an effective unary increase of mass $t$ at $i\in V$, the new mark freezes $i$ at its increased top. By \eqref{eq:cone}, Lemma~\ref{lem:marked} and the lower-dimensional assertion,
\begin{equation}\label{eq:unary}
 \Delta_P\chi_Y(D)=t\lambda_Y\Phi_{V\sm\{i\}}(D)
                   =\lambda_Y\Delta_P\Phi_V(D).
\end{equation}
The second equality holds because only the singleton at $i$ uses $w_i$. Two arbitrary poles admit a common upper pole after refinement. Compare each to that pole, one axis at a time.
\end{proof}

Label distinct active vertices along a path by $1,\ldots,k$, $k\ge3$, irrespective of the original ordering. Orient the path forward and the closing edge from $1$ to $k$. Denote this cycle by $C$, its exterior by $O=V\sm V(C)$, and prescribe smooth compact effective increments $A_i$ on $i,i+1$ and $B$ on $1,k$. Here $B$ denotes the closing increment. We will only need
\begin{equation}\label{eq:halves}
 \supp_t A_i\subseteq[1,\infty),\qquad \supp_t B\subseteq(-\infty,-1].
\end{equation}
There is no support or sign condition on the base seams. Define
\begin{equation}\label{eq:convolution}
 \begin{aligned}
 (a*b)(z)&=\int_Z a(x)b(x^{-1}z)\dd x,\qquad D_*=A_1*\cdots*A_{k-1},\\
 \Delta_C&=\Delta_{A_1}\cdots\Delta_{A_{k-1}}\Delta_B .
 \end{aligned}
\end{equation}
Substitution $z=xy$ and Fubini give $\mu(a*b)=\mu(a)\mu(b)$, $\nu(a*b)=\nu(a)\nu(b)$ and $X(a*b)=X(b)X(a)$. Indeed $R$ is multiplicative and $\rho(gh)^{-1}=\rho(h)^{-1}\rho(g)^{-1}$. The same calculation applies to smooth signed seams, whose convolution is again admissible since one may lower the common balanced decay rate slightly while keeping it above $1/2$.

\begin{lem}[Surviving covers]\label{lem:saturation}
At every base, including arbitrary chords and seams to $O$,
\begin{equation}\label{eq:saturation}
 \Delta_C\Phi_V=
 \bigl(\mu(D_*)\nu(B)+\nu(D_*)\mu(B)-2Q_0(D_*,B)\bigr)\Phi_O .
\end{equation}
\end{lem}
\begin{proof}
A term in the expansion must use each of the $k$ distinct increments. A singleton can carry one at one endpoint. A pair can carry only one distinct increment, even through its quadratic term, and consumes both endpoints. Orient each longer cycle block and assign each selected matrix to its tail. A proper nonempty run of selected matrices has a terminal vertex in $V(C)$ which the block consumes without assigning it to a selected tail. No other block can use that vertex. With only $k$ available vertices, neither loss is possible. Thus all selected cycle blocks must be selected in full. Among the prescribed edges only the entire cycle closes.

For the full cycle, \eqref{eq:packet} identifies the negative trace pairing of $X(D_*)$ and $X(B)$ with $-2Q_0(D_*,B)$. Otherwise all $k$ singletons are used. The two bijective endpoint assignments give the displayed products of masses. The remaining blocks form any cover of $O$ with the original widths. Absolute convergence justifies the finite expansion under the sums.
\end{proof}

Our next goal is $\Delta_C\cF_Y\le0$ for \eqref{eq:halves}. Fix every exterior width equal to one common sufficiently large $M$. The leading term of $\Phi_O$ is $M^{|O|}$, so we can ensure $\Phi_O>0$, also when $O$ is empty. Choose allowances for all unchanged active seams incident with $O$ and cover their exterior entries strictly. Keep $M$, those choices and the exterior seams fixed through all subdivisions. At other initial exterior widths the discrepancy difference is identical by Lemma~\ref{lem:unary}. Changing only the interior unary poles now preserves both $\Delta_C\cF_Y$ and \eqref{eq:saturation}, and hence $\Delta_C\chi_Y$. The same argument works for each translated base in the subdivision.

\section{Propagation and the one-sided bound}\label{sec:propagation}
\subsection{Comparison of two quotients of sections}
Start with $G_1=A_1$. Successively choose a compact effective guard $G_r$ on $1,r+1$, $2\le r<k$, satisfying
\begin{equation}\label{eq:triangle-rule}
 G_r(xy)\ge G_{r-1}(x)+e^{-t_x} A_r(y)
 \quad\bigl(G_{r-1}(x)>0,\ A_r(y)>0\bigr).
\end{equation}
Here $x=z_1z_r^{-1}$ and $y=z_r z_{r+1}^{-1}$. Converting from vertex $r$ to vertex $1$ multiplies the second thickness by $e^{-t_x}$, as required by \cite[Definition 11.7, Rule 4, p.~69]{SAC}. Smooth plateaus on small neighborhoods of compact product supports suffice. By \eqref{eq:halves} the neighborhoods can keep the time support of $G=G_{k-1}$ in a fixed compact interval of $[0,\infty)$. Let $P$ be a pin divisor on $k$ meeting the local costs of $G,B$ in the orientation $1,k$ \cite[Definition 6.3 and Lemma 6.4]{SAC}.

\begin{prop}[The closing cut]\label{prop:closing}
With exterior widths fixed as in Section~\ref{sec:difference},
\begin{equation}\label{eq:one-pin}
 \Delta_C\chi_Y(D)\le
 \lambda_Y\mass(P)\left(\prod_{i=1}^{k-1}\mu(A_i)\right)\Phi_O .
\end{equation}
\end{prop}
\begin{proof}
Set $D'=D+\sum_i A_i+B$. Raise the interior unary parts at the base and hence at the common top $D'$ until all corners used below have strict active margins. This is a finite list, including the translated pair slots for every guard, the path at $D',D'-B,D'-P$, and all their faces. Only interior seams vary. The last paragraph of Section~\ref{sec:difference} permits these choices. Write
\begin{equation}\label{eq:section-image}
 W=H^0Y(D'),\qquad W_T=\im\bigl(H^0Y(D'-T)\longrightarrow W\bigr).
\end{equation}
A pair $G_{r-1},A_r$ is a forest. The disjoint compact seams $G,B$ have disjoint effective null majorants by the construction after \cite[Definition 11.2]{SAC}, hence form a contact. These pairs are regular by \cite[Lemma 11.16 and Theorem 11.23]{SAC}. For each such pair $U,V'$ with guard $T$, Rules 3 and 4 and \cite[Proposition 11.17, p.~73]{SAC} imply that its guard increase acts by zero even after all inactive cuts. In particular, the following composite vanishes.
\begin{equation}\label{eq:guard-map}
 H^0Y(D'-T)\longrightarrow W\longrightarrow
 H^0K_{U,V'}Y(D')=W/(W_U+W_{V'}).
\end{equation}
By naturality it factors through the map on $H^0K_{U,V'}Y$ from $D'-T$ to $D'$. The quotient description follows by truncating the wide corners before totalization. Thus $W_T\subseteq W_U+W_{V'}$. Iteration yields
\begin{equation}\label{eq:chain}
 W_P\subseteq W_G+W_B\subseteq \sum_{i=1}^{k-1}W_{A_i}+W_B.
\end{equation}
This deduction uses the actual map \eqref{eq:guard-map}. It requires no assertion that taking sections preserves a sum of sheaf images.

Let $Z'=K_{A_1,\ldots,A_{k-1}}Y$. By Lemma~\ref{lem:tree} the path slots at $D'$ and $D'-B$ are concentrated in degree zero. Consequently $K_B Z'(D')$ has only degrees $-1,0$. The marked path $K_P Z'(D')$ is concentrated in degree zero. With $N=\sum_i W_{A_i}$, the comparison is the epimorphism
\begin{equation}\label{eq:epi}
 \pi\colon H^0K_PZ'(D')=W/(N+W_P)
 \ \twoheadrightarrow\ W/(N+W_B)=H^0K_BZ'(D').
\end{equation}
Both use the same top and in general different lower corners. Additivity gives the exact loss
\begin{equation}\label{eq:loss}
 \chi(K_PZ'(D'))-\Delta_C\chi_Y(D)
    =\len\ker\pi+\len H^{-1}K_BZ'(D')\ge0 .
\end{equation}
Evaluate the first term on the left by taking the unary difference at $k$ first. The base for these differences is $D'-P-\sum_i A_i$. Equation~\eqref{eq:unary} gives $\lambda_Y\mass(P)\Phi_{V\sm\{k\}}$. Now $A_{k-1}$ changes only the width of $k-1$ in this polynomial. Its difference forces that singleton and supplies $\mu(A_{k-1})$. Continuing backwards removes one vertex at a time, even in the presence of other seams. The result is the right side of \eqref{eq:one-pin}.
\end{proof}

\subsection{One pin valid throughout a small support}
For a place $v$ of $F$ over $u$ put $\beta_v=[F_v:\Q_u]/[F:\Q]$. We recall the potentials of \cite[\S13.4, p.~100]{SAC} for the closing seam $B$. At infinity let $h_+=1$ and let $h_-$ be complex conjugation at $v$. At a finite place over $q$ put $l=\log q$, with inertia $I_v$ and an arithmetic Frobenius lift $\phi_v$. On the fixed nonnegative time interval containing the guards, put
\begin{equation}\label{eq:potentials}
\begin{aligned}
 V_v^B(t,g)&=\tfrac12\sum_{\sigma=\pm1}\int_\R
      \frac{B(y,gh_\sigma)}{|e^{-t}-\sigma e^{-y}|}\dd y &&(v\mid\infty),\\
 V_v^B(t,g)&=l\sum_{m\in\Z\sm\{0\}}e^{\min(t,t+ml)}
       \frac{1}{|I_v|}\sum_{a\in I_v\phi_v^m}B(t+ml,ga) &&(v\mid q).
\end{aligned}
\end{equation}
These are continuous there. At infinity the denominators are bounded away from zero. At finite places a nonzero offset has $|m|\log q$ bounded by the total time span. Hence a fixed finite set $J$ of places suffices for all the potentials and all mixed local tests below. Write $V^B=\sum_{v\in J}\beta_v V_v^B$.

\begin{lem}[Uniform cost]\label{lem:uniform}
Subdivide each $A_i$ into finitely many nonnegative smooth pieces, each of a single group label, with both time diameter and height at most $\delta$. For every $\epsilon>0$, all sufficiently small $\delta>0$ have the following property. For each tuple of nonzero pieces $a_i$, there are successive guards and a single pin divisor $P$ as above such that, simultaneously for every $z_i\in\supp a_i$,
\begin{equation}\label{eq:uniform}
 \mass(P)\le V^B(z_1\cdots z_{k-1})+\epsilon .
\end{equation}
\end{lem}
\begin{proof}
A smooth partition of unity followed by division into equal fractions gives the subdivision. For each product use a plateau in the product label extending the sum of the two time intervals by at most $\delta$ at either end. The conversion factors in \eqref{eq:triangle-rule} are bounded on the fixed compact neighborhoods of the partial sums. By induction the last guard has one label, diameter at most $3k\delta$ and height at most $c_k\delta$, and its closed support contains the product of the piece supports. Shrink $\delta$ so all guards stay in the chosen interval. The constants do not depend on the number of pieces.

We apply the tests of \cite[Definition 6.3, p.~30]{SAC} to the last guard and $B$, with no initial pin. Call their points red and blue, respectively. At a finite place the test for an active pair $x,y$ in one orbit, with $x$ red, caps every contact with $x$ at $M(x,y)$. Since $3k\delta<\log 2$ and the red label is fixed, there is only one red point in that orbit. The red contribution is bounded by $c_k\delta M(x,y)=O(\delta)$, uniformly since the times differ and $v$ lies in $J$. The blue contribution is at most its uncapped value $V_v^B(x)$. Indeed the distinct-time contact is $l e^{\min(t_x,t_y)}/|I_v|$ on the corresponding Frobenius coset. No equal-time ramification term enters.

At infinity the unique red label fixes the chart. Choose the sign of the coordinate so that the red point has coordinate $e^{-t_x}$. In the infimum use the point at distance $\sqrt\delta$ from it toward the blue point. Time separation and compactness put this point strictly between them. Every red coordinate is within $O(\delta)$ of the starting point, so its denominator is at least $\sqrt\delta/2$. The red integral is $O(\delta^2/\sqrt\delta)$. All blue denominators remain uniformly positive and changing the test coordinate changes their integral by $O(\sqrt\delta)$. This bounds the test by $V_v^B(x)+O(\sqrt\delta+\delta^{3/2})$.

Any point $z$ of the guard support has the same label and is within $3k\delta$ in time of $x$. Replace $V_v^B(x)$ by $V_v^B(z)$ at the cost of a common modulus of continuity $\omega(3k\delta)$. The bound is independent of the active pair, so it survives both the infimum and the supremum in the cost. Choose $\delta$ so the combined error at every $v\in J$ is at most $\epsilon/(1+\sum_{v\in J}\beta_v)$. Use the required suprema as durations on $J$, zero elsewhere. Empty tests have cost zero. The resulting pin has mass the weighted sum of those durations, which proves \eqref{eq:uniform}. The estimates refine the comparison of \cite[Lemma 13.8, pp.~100--102]{SAC} by making the choice uniform over path tuples.
\end{proof}

\begin{prop}[Mixed inequality]\label{prop:mixed}
For every base twist and increments satisfying \eqref{eq:halves},
\begin{equation}\label{eq:mixed}
 \Delta_C\cF_Y(D)\le0 .
\end{equation}
\end{prop}
\begin{proof}
If an increment vanishes this is immediate. Otherwise order the pieces of each path edge. Telescope that edge difference as the sum of its piece differences translated by the preceding pieces. Multiplying these finite sums gives one term per tuple, with $B$ unchanged. At each translated base apply Proposition~\ref{prop:closing} with the pin in Lemma~\ref{lem:uniform}. The interior poles may be chosen separately by Lemma~\ref{lem:unary} and \eqref{eq:saturation}. The same $\lambda_Y$ and positive $\Phi_O$ occur in every term.

Multiply \eqref{eq:uniform} by $\prod_i a_i(z_i)$ and integrate on the product. The measures are finite on these supports and the potential is bounded there. Fubini and the convolution identity, followed by summation over the tuples, give
\begin{equation}\label{eq:limit}
 \Delta_C\chi_Y(D)\le\lambda_Y\Phi_O\left(
 \int_Z D_*(z)V^B(z)\dd z+\epsilon\prod_i\mu(A_i)\right).
\end{equation}
No division by a mass or by $\lambda_Y$ occurs. The coefficient of $\epsilon$ is fixed. Let $\epsilon$ tend to zero. The supports of $D_*$ and $B$ have positive time distance, so \cite[Lemma 13.7, p.~100, from (6.1)--(6.2)]{SAC} gives
\begin{equation}\label{eq:explicit}
 \int_Z D_*V^B\dd z
 =\mu(D_*)\nu(B)+\nu(D_*)\mu(B)-2Q_0(D_*,B).
\end{equation}
Compare \eqref{eq:saturation} and use unary independence to return to the original exterior widths. This proves \eqref{eq:mixed}.
\end{proof}

\section{Deleting one edge by positive interpolation}\label{sec:interpolation}
At fixed $d$ we now induct on the number $m$ of nonnull active edges. Assume the assertion for at most $m-1$ such edges, for all choices of the frozen data. Lemma~\ref{lem:marked} covers every forest. We need an estimate only at an edge whose removal falls under this induction.

Fix $\eta=1/4$. For a real smooth balanced representative $f$ use the norm
\begin{equation}\label{eq:norm}
 \|f\|_{\eta,j}=\max_{0\le h\le j}\sup_{t,g}e^{\eta|t|}|\partial_t^h f(t,g)|.
\end{equation}
The estimates we need are \cite[Theorem 5.13, pp.~27--28 and Lemma 13.9, (13.5), p.~102]{SAC}, with interpolation from \cite[Corollary 6.5, p.~23]{Artin}. Choose $j\ge2$ large enough for both the order-zero interpolation bound at output decay one and the allowance bound. On any of $(-\infty,0]$, $(-\infty,-1]$ and $[1,\infty)$ one may interpolate the packet of $f$ by a nonnegative smooth function $H$ supported there, with
\begin{equation}\label{eq:interpolation}
 \cP(H)=\cP(f),\qquad \|H\|_{1,0}\le c\|f\|_{\eta,j},\qquad
 \mu(R^{-1/2}H)+\nu(R^{-1/2}H)\le c'\|f\|_{\eta,j}.
\end{equation}
Each half-line contains, for $L\ge1$, an interval of length $L$ with midpoint within $2L$ of zero. Hence the center can be zero throughout. The last estimate integrates the two weights $e^{\pm t/2}$ against the decay bound. All derivatives of the output have decay one, with higher input norms allowed for higher derivatives. For any seam with packet $\cP(f)$ some allowance has both entries at most $c''\|f\|_{\eta,j}$. This last statement uses only (13.5) of the cited lemma.

\begin{lem}[Estimate at a removable edge]\label{lem:small}
Fix at most $m$ active pairs, including $e$, outside which all active packets vanish. Suppose their smooth balanced representatives of decay $\eta$ are bounded in \eqref{eq:norm}, and the representative $f_L$ at $e$ satisfies $\epsilon_L=\|f_L\|_{\eta,j}\to0$. Then $|\cF_Y(D_L)|\le c_0\epsilon_L$ for all sufficiently large $L$, uniformly in the active unary data.
\end{lem}
\begin{proof}
If $\epsilon_L=0$ use the induction on $m$. Otherwise apply \eqref{eq:interpolation} on $(-\infty,0]$ to $f_L$ and $-f_L$. The resulting effective seams $h_L,k_L$ have packets $X(p_e)$ and $-X(p_e)$ and both masses $O(\epsilon_L)$. Compare
\begin{equation}\label{eq:sandwich}
 D_L-h_L\ \le\ D_L\ \le\ D_L+k_L .
\end{equation}
The outer twists have null packet at $e$. By Lemma~\ref{lem:unary} prescribe all active widths of the middle twist equal to a fixed large constant, compensating the actual incident masses separately for each $L$. The allowance bound on the representatives and the small changes of widths make all three twists strictly wide in the active variables. By Lemmas~\ref{lem:marked} and \ref{lem:tree}, their Euler characteristics are section lengths in the order shown. The two outside values equal $\lambda_Y\Phi_V$ at their respective twists by induction.

Integration by parts twice gives $\|\cP(f)_{\rho,\gamma}\|_{\HS}\le c_F\|f\|_{\eta,j}(1+|\gamma|)^{-2}$. The unit-window estimate of \cite[Lemma 5.1, pp.~22--23]{SAC} makes the square sum $O(\|f\|_{\eta,j}^2)$. Hence the energy at $e$ is $O(\epsilon_L^2)$, and each cycle through $e$ contributes $O(\epsilon_L)$ by the estimate after \eqref{eq:trace}. All other packet factors stay bounded. Only the two endpoint widths move, by $O(\epsilon_L)$. The finite cover expansion therefore changes by $O(\epsilon_L)$ on either side. Squeezing the middle length proves the claim.
\end{proof}

\begin{proof}[\normalfont\bfseries Proof of Theorem~\ref{thm:rr}]
If the graph is not a forest, choose a simple cycle of nonnull edges and orient its increments as in Section~\ref{sec:difference}. On each edge $e$ of the cycle choose independently whether its original signed seam $p_e$ will be the lower or upper endpoint of an effective increase. Use \eqref{eq:interpolation} to obtain an effective seam $U_e$, on the right half-line in \eqref{eq:halves} along the path and on the left half-line for the closing edge. With $b_e=1$ for a lower choice and $b_e=0$ for an upper choice, require
\begin{equation}\label{eq:endpoint}
 X(U_e)=(1-2b_e)X(p_e),\qquad X\bigl(p_e+(2b_e-1)U_e\bigr)=0 .
\end{equation}
Use the reversal rule to write these seams back in the fixed ordering. There is no compactness requirement on $U_e$. Take smooth cutoffs $0\le\zeta_L\le1$ equal to one on $[-L,L]$ and zero outside $[-L-1,L+1]$, with each derivative bounded independently of $L$. Then $U_{e,L}=\zeta_L U_e$ satisfies \eqref{eq:halves} in its chosen orientation and
\begin{equation}\label{eq:tail}
 \|R^{1/2}(U_e-U_{e,L})\|_{\eta,j}\longrightarrow0 .
\end{equation}
This follows from the product rule and the stronger output decay. Use the base $p_e-(1-b_e)U_{e,L}$ on each chosen edge. The corner specified by the choices is exactly $D$ for every $L$. Every other corner changes at least one chosen edge. By \eqref{eq:endpoint} the packet on that edge is represented, up to sign, by the discarded balanced tail. All remaining packets have uniformly bounded representatives. Each touched edge was originally nonnull, so there are still at most $m$ nonnull active edges. Lemma~\ref{lem:small} makes the discrepancy at each other corner tend to zero.

There are only $2^k$ corners. The coefficient of $D$ in the forward difference is $(-1)^{\sum_e b_e}$. Passing to the limit in Proposition~\ref{prop:mixed} gives
\begin{equation}\label{eq:parity}
 (-1)^{\sum_e b_e}\cF_Y(D)\le0 .
\end{equation}
Changing one choice reverses the sign while retaining the same designated twist. Thus $\cF_Y(D)=0$. This completes first the induction on $m$ and then the induction on $d$. Set $S=\varnothing$ in \eqref{eq:marked} and use the arithmetic normalization proved in Section~\ref{sec:frame}.
\end{proof}

\section{The triangle at zero width}\label{sec:triangle}
On three axes write $D=B+a_{12}+b_{23}+c_{13}$ with signed additive seams. Reversing $13$ in the cyclic product gives
\begin{equation}\label{eq:triangle-trace}
 T(a,b,c)=\sum_{\rho,\gamma}\Real\tr(X(c)^*X(b)X(a))_{\rho,\gamma}
          =2Q_0(a*b,c).
\end{equation}
The second equality follows from \eqref{eq:packet} and the order of multiplication in \eqref{eq:convolution}. Applying Theorem~\ref{thm:rr} to the five covers gives
\begin{equation}\label{eq:triangle}
 \chi_{\cR}(D)=\lambda\bigl(w_1w_2w_3-E(a)w_3-E(b)w_1-E(c)w_2-T(a,b,c)\bigr).
\end{equation}
For $D=B-a_{12}-b_{23}-c_{13}$ the last term inside the parentheses becomes $+2Q_0(a*b,c)$ in the displayed input profiles. The widths must also be read with the three minus signs.

\begin{cor}[Eight corners and the defect in degree minus one]\label{cor:eight}
Let $a,b,c$ be compact effective cuts on $12,23,13$, respectively. At any common top $D'$ put $K=K_{a,b,c}\cR(D')$ and
\begin{equation}\label{eq:lambda-three}
 \Lambda=\mu(a)\mu(b)\nu(c)+\nu(a)\nu(b)\mu(c).
\end{equation}
Then the alternating sum on the eight corners is
\begin{equation}\label{eq:eight}
 \sum_{J\subseteq\{1,2,3\}}(-1)^{|J|}
 \chi_{\cR}\left(D'-\sum_{j\in J}q_j\right)
 =\chi(K)=\lambda\bigl(\Lambda-T(a,b,c)\bigr),\quad (q_1,q_2,q_3)=(a,b,c).
\end{equation}
Suppose all eight corners are wide. Put $V'=H^0\cR(D')$ and $U_i=\im(H^0\cR(D'-q_i)\to V')$. Then only degrees $-1,0$ can occur and
\begin{equation}\label{eq:defect}
 H^0K\simeq\frac{V'}{U_1+U_2+U_3},\qquad
 H^{-1}K\simeq\frac{U_3\cap(U_1+U_2)}
 {(U_3\cap U_1)+(U_3\cap U_2)} .
\end{equation}
\end{cor}
\begin{proof}
The first equality of \eqref{eq:eight} is \eqref{eq:cone}. In the third difference of \eqref{eq:triangle}, each energy term lacks one edge variable. The product of widths contributes the two endpoint assignments in \eqref{eq:lambda-three}, and the trilinear term contributes $-T$. This argument requires no separation. In particular the additive correction for the displayed profiles is $\chi(K)-\lambda\Lambda$, and the subtractive correction is $\lambda\Lambda-\chi(K)$.

Every two of the cuts form a forest. Their double slots at the two levels of the third cut are concentrated in degree zero by the forest bound and wide truncation. The intersection identity in \cite[Lemma 11.16]{SAC} identifies the image of the twist lowered by $q_3+q_i$ with $U_3\cap U_i$ for $i=1,2$. Thus the third cone is represented in degrees $-1,0$ by
\begin{equation}\label{eq:third-cone}
 U_3/\bigl((U_3\cap U_1)+(U_3\cap U_2)\bigr)
 \longrightarrow V'/(U_1+U_2).
\end{equation}
Its kernel and cokernel give \eqref{eq:defect}. No distributive law for the three subobjects is assumed.
\end{proof}

\begin{prop}[Equal energies and opposite Euler characteristics]\label{prop:example}
In one arithmetic realization there are two compact signed triangles whose widths all vanish and whose six edge energies equal the same positive number. Their Euler characteristics are nonzero and opposite. All three additive seams of the negative example are effective.
\end{prop}
\begin{proof}
We give a compact example for which the separated explicit formula itself certifies strict positivity. Write $P(b_0,b_1,b_2,b_3)$ for a smooth function with values in $[0,1]$, equal to one on $[b_1,b_2]$ and zero outside $(b_0,b_3)$, independent of the group label. Take
\begin{equation}\label{eq:pulse}
 \begin{aligned}
 T&=4\log 2,\qquad L=1+e^{T+1},\qquad \delta=(12L)^{-1},\\
 a&=P(0,\delta,2\delta,3\delta),\\
 p&=P(\delta-T,4\delta/3-T,5\delta/3-T,2\delta-T).
 \end{aligned}
\end{equation}
Since $T\ge2$ and $\delta\le1/12$, the time supports lie in $[0,1]$ and $[-T,-1]$. In \cite[Lemma 13.7, p.~100]{SAC} take the starting seam to be $a$ and the second seam to be $p$. In \eqref{eq:potentials} keep just $q=2$, $m=-4$. The sum of $\beta_v$ over $v\mid2$ is one and the label average preserves $p$. The resulting contribution is $(\log 2)\int a(t)e^{t-T}p(t-T)\dd t=(\log 2)\nu(p)$, since $a(u+T)=1$ wherever $p(u)>0$. All other contributions are nonnegative. Using $\mu(p)\le e^T\nu(p)$, $\nu(a)\le e\mu(a)$, $\mu(a)\le3\delta$ and $\log 2\ge1/2$, we obtain
\begin{equation}\label{eq:pulse-bound}
 2Q_0(a,p)\le\bigl(L\mu(a)-\log 2\bigr)\nu(p)\le-\nu(p)/4<0 .
\end{equation}
The last inequality follows from the positive-length plateau of $p$. Thus $X(a)$ cannot vanish. Put $d=a*a$. Then $d$ is smooth, nonnegative and compactly supported, with $\mu(d)=\mu(a)^2>0$. Only the trivial type contributes, so a nonzero scalar entry of $X(a)$ has nonzero square in $X(d)$. This proves $E(a),E(d)>0$. More generally the same positivity holds for any nonzero nonnegative smooth compactly supported $a(t)$ by \cite[Proposition 5.7, (5.1), pp.~24--25]{SAC}.

For a real $s$ use $(a,a,sd)$ in the order $12,23,13$. Choose the three signed unary poles to have widths
\begin{equation}\label{eq:compensation}
 -\mu(a)-s\mu(d),\qquad -\nu(a)-\mu(a),\qquad -\nu(a)-s\nu(d).
\end{equation}
Signed multiples of a uniform pin of unit mass realize these widths. Thus \eqref{eq:width} is zero at every vertex. Since $X(d)=X(a)^2$, formula \eqref{eq:triangle} yields $\chi_{\ar}(a,a,sd)=-2sE(d)$. Taking $s=\pm1$ already preserves the three energies across the two examples. To equalize them within each example as well, put
\begin{equation}\label{eq:equal}
 s_0=\sqrt{E(a)/E(d)},\qquad E(\pm s_0d)=E(a),\qquad
 \chi_{\ar}(a,a,\pm s_0d)=\mp2\sqrt{E(a)E(d)} .
\end{equation}
The choice $s=s_0$ gives a negative value, whereas the matching sum is zero and the positive-square-root determinant is $2E(a)^{3/2}>0$. This settles the question in~\cite[p.~111]{SAC}.
\end{proof}

\begin{prop}[Compact translations]\label{prop:shift}
Even with all additive seams effective and compact, zero widths and three fixed equal energies admit different arithmetic Euler characteristics.
\end{prop}
\begin{proof}
Translate each seam of $(a,a,s_0d)$ independently by $p^{(u)}(t)=e^{-u/2}p(t-u)$. Its balanced function translates without a factor, so the packet acquires the scalar $e^{i\gamma u}$. Its masses become $e^{-u/2}\mu(p)$ and $e^{u/2}\nu(p)$. Compensate them anew by unary poles as in \eqref{eq:compensation}. Only the trivial type contributes. With $A_\gamma=X(a)_{\mathrm{triv},\gamma}$ and $\theta=u_{12}+u_{23}-u_{13}$ we obtain
\begin{equation}\label{eq:shift}
 \chi_{\ar}(\theta)=-s_0\sum_{\gamma}|A_\gamma|^4\cos(\gamma\theta),
 \qquad \chi_{\ar}''(0)=s_0\sum_{\gamma}\gamma^2|A_\gamma|^4>0 .
\end{equation}
Repeated integration by parts and the unit-window count justify two termwise differentiations. Positivity follows from $E(d)>0$ and the absence of a central zero for the trivial type \cite[p.~28]{SAC}. Thus arbitrarily small changes of the closing translation change $\chi_{\ar}$, with the energies and widths fixed.
\end{proof}

\section{The two cohomology objects}\label{sec:cohomology}
\begin{cor}[One zero width]\label{cor:sign}
On three axes, if any adjusted width vanishes, the only possible cohomology is in degrees $1,2$. In particular
\begin{equation}\label{eq:middle}
 \chi_{\cR}(D)=\len H^2\cR(D)-\len H^1\cR(D).
\end{equation}
A positive value forces $H^2\ne0$ and a negative value forces $H^1\ne0$.
\end{cor}
\begin{proof}
Count just the zero-width axis in each test of \eqref{eq:inertia}. This gives the bounds $1$ and $3-1=2$. Now use additivity and nonnegativity of length.
\end{proof}

Assume now that all three adjusted widths vanish. Choose effective uniform unary pins $P_i$ of masses $t_i>0$ large enough for strict margins at all vertices with a fixed choice of seam allowances. Put
\begin{equation}\label{eq:pin-cube}
 \begin{aligned}
 D^+&=D+P_1+P_2+P_3,& V_J&=H^0 K_{(P_i)_{i\in J}}\cR(D^+),\\
 W&=V_\varnothing,& U&=V_{\{1,2,3\}},\qquad V_i=V_{\{i\}} .
 \end{aligned}
\end{equation}
Each slot here is concentrated in degree zero by Lemma~\ref{lem:marked}. The maps for adding cuts include the summands omitting the new cut. They commute as restrictions, as in \cite[Proposition 11.18 and proof of Corollary 11.24]{SAC}.

\begin{prop}[Compression of the pin cube]\label{prop:cube}
Identify each $V_{\{i,j\}}$ with $U$ by restriction. Then $V_i$ are subobjects of $U$, with a common subobject $W$, and
\begin{equation}\label{eq:pin-length}
 \len U=\lambda t_1t_2t_3,\qquad \len(U/V_i)=\lambda t_i E_{jk}
 \quad(\{i,j,k\}=\{1,2,3\}).
\end{equation}
For the diagonal quotient map $\delta\colon U\to\bigoplus_i U/V_i$ the original objects satisfy
\begin{equation}\label{eq:objects}
 H^1\cR(D)\simeq(V_1\cap V_2\cap V_3)/W,\qquad
 H^2\cR(D)\simeq\coker\delta .
\end{equation}
\end{prop}
\begin{proof}
The homotopy fiber of adding a pin to a slot is that slot translated down by the pin. This follows from the defining cone in \eqref{eq:slot}, naturally in every other cut. For the restriction from a pair to $U$, the fiber has one active axis of width zero, so Lemma~\ref{lem:marked} bounds its degrees below by one and above by zero. This gives the asserted isomorphisms. For $V_i\to V_{\{i,j\}}$, the fiber has active widths $0,t_k$ on $j,k$. Its only possible degree is one by the same singleton test. Its Euler characteristic is $-\lambda t_i E_{jk}$ by the two-axis forest calculation. The exact sequence gives injectivity and the quotient length in \eqref{eq:pin-length}. Commutativity makes the inclusion into $U$ independent of $j$. The fiber of $W\to V_i$ has zero $H^0$ by inertia at $i$, which gives the common inclusion of $W$. The length of $U$ is the normalization in dimension zero from \eqref{eq:marked}.

Iterating the fiber description in the three directions gives $\cR(D)$ as the total fiber. More explicitly, in one direction the fiber of the inclusion into a cone projects to the lowered complex with contractible kernel. The projection respects the other directions, and finite totalization preserves the comparison. Good truncation at the eight vertices gives, in degrees $0,1,2,3$,
\begin{equation}\label{eq:four}
 W\longrightarrow V_1\oplus V_2\oplus V_3
 \longrightarrow U^{\oplus3}\longrightarrow U
\end{equation}
with alternating restriction signs. Enlarge the degree-one term to $U^{\oplus3}$. The quotient complex is $\bigoplus_i U/V_i$ in degree one. In the enlarged complex include $W\to U$ by the identity and the diagonal. The quotient is split exact. Indeed, for the standard signs its first map sends $(x_1,x_2,x_3)$ modulo the diagonal to $(x_2-x_1,x_3-x_1,x_3-x_2)$ and the next sends $(a,b,c)$ to $a-b+c$. On the kernel of the second map, the inverse of the first is $(a,b,c)\mapsto(0,a,b)$ modulo the diagonal, and the last map splits on the first factor. These are identities of biproduct maps in $\cC$.

The map from the two-term complex to the degree-one quotient is $\delta$ in degree one. Taking its homotopy fiber identifies \eqref{eq:four}, up to quasi-isomorphism, with
\begin{equation}\label{eq:compressed}
 W\lhook\joinrel\longrightarrow U\xrightarrow{\ \delta\ }\bigoplus_i U/V_i
 \qquad (0,1,2).
\end{equation}
Taking cohomology proves \eqref{eq:objects}.
\end{proof}

Put $C_0=\chi_{\cR}(D)$, $S_0=\lambda(t_1E_{23}+t_2E_{13}+t_3E_{12})$ and $r=\len(\im\delta)$. Formula \eqref{eq:triangle} at $D^+$ gives $\len W=\lambda t_1t_2t_3-S_0+C_0$. Therefore
\begin{equation}\label{eq:rank}
 \len H^1\cR(D)=S_0-C_0-r,\qquad \len H^2\cR(D)=S_0-r .
\end{equation}
The common image length cancels from \eqref{eq:middle}. The formula does not evaluate it from the packets or show that it varies among realizations. In particular $C_0=0$ gives equality of the two lengths alone.

\par\medskip\noindent{\small\textbf{Acknowledgments and disclosure.}\quad The authors used ChatGPT and Codex for mathematical derivations, proof review and bilingual editing. This mathematical text is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.\par}
\pdfbookmark[1]{References}{bibliography}
\begingroup
\small\linespread{1.04}\selectfont\raggedright

\endgroup

\end{document}